\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.85in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A sharp bound for the largest of four to eight normalized sign tests},
  pdfauthor={Aafi Khan Malek · Independent researcher · ORCID 0009-0008-3211-5028},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{A sharp bound for the largest of four to eight normalized sign
tests}
\author{Aafi Khan Malek · Independent researcher · ORCID
0009-0008-3211-5028}
\date{\href{mailto:aafimalek2032@gmail.com}{aafimalek2032@gmail.com}\\[4pt]4 December 2026}

\begin{document}
\maketitle
\begin{abstract}
For a real matrix with four to eight Euclidean unit rows, we determine
the maximum mean of the largest absolute response to a uniform sign
vector of dimension four to eight. The exact value depends only on the
row count. The square cases of orders six through eight supply matching
upper bounds for Steinerberger's earlier candidate values. The upper
bound follows from a one-row excess estimate with an exact finite
certificate on the eight-cube. A Lean kernel check verifies optimality
and attainment.
\end{abstract}

Let \(X\) have independent uniform signs in \(d\) coordinates. For a
real matrix with \(k\) Euclidean unit rows, let
\(\beta(A)=\mathbb E\max_{1\le i\le k}|\langle a_i,X\rangle|\).

\textbf{Theorem (computer-assisted).} For all integers \(4\le d\le8\)
and \(4\le k\le8\),
\[\max_{\substack{A\in\mathbb R^{k\times d}\\ \|a_i\|_2=1\ \forall i}}\beta(A)=\frac{(8-k)\sqrt3+2(k-4)}4.\]

In particular the square optima in dimensions 6, 7 and 8 are
\(1+\sqrt3/2\), \((6+\sqrt3)/4\) and \(2\). Steinerberger reported the
corresponding lower bounds and candidate matrices, crediting Dmitriy
Kunisky with the order-eight construction. The upper bound proved here
applies to every choice of real unit rows.
\href{https://arxiv.org/pdf/2402.03205}{Steinerberger, §§2.6--2.8}

\subsection{A bound for one row}\label{a-bound-for-one-row}

Pad the direction with zeros to work in dimension eight. Put
\(t=2\sqrt3-2\) and \(B=32(2-\sqrt3)\). For any set \(S\) of vertices of
\(\{-1,1\}^8\) containing at most one point from every antipodal pair,
write \(m=|S|\) and \(v(S)=\sum_{x\in S}x\). The key inequality is
\[\|v(S)\|_2\le L(m)=tm+B.\]

For \(48\le m\le128\), Cauchy--Schwarz gives
\(\langle u,v(S)\rangle^2\le m\sum_{x\in S}\langle u,x\rangle^2\le128m\)
for every unit \(u\). In the last step the squared projections sum to
256 on the whole cube by orthogonality, and the two members of each
antipodal pair contribute equally. At \(m=48\),
\(L(48)=32(2\sqrt3-1)>32\sqrt6=\sqrt{128\cdot48}\) since \(7>4\sqrt3\).
The slope of \(L\) exceeds the slope \(\sqrt{2/3}\) of the square root
there and the square root is concave.

For \(0\le m\le47\) we compute \(F(m)=\max_{|S|=m}\|v(S)\|_2^2\) over
\textbf{all} subsets of the eight-cube. Both methods below give the same
table.

\begin{longtable}[]{@{}rl@{}}
\toprule\noalign{}
Starting \(m\) & Consecutive values of \(F(m)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 0, 8, 28, 56, 96, 136, 188, 248 \\
8 & 320, 392, 456, 528, 608, 696, 796, 904 \\
16 & 1024, 1096, 1180, 1272, 1376, 1488, 1608, 1720 \\
24 & 1856, 1976, 2108, 2248, 2400, 2552, 2716, 2888 \\
32 & 3072, 3144, 3228, 3320, 3424, 3528, 3644, 3768 \\
40 & 3904, 4024, 4156, 4296, 4448, 4600, 4764, 4936 \\
\end{longtable}

Comparing each entry with \(L(m)^2\) proves the claim; the line touches
the table at \(m=16\) and \(m=32\). One program squares and compares
integers in \(\mathbb Q(\sqrt3)\). The second uses rational bounds on
\(\sqrt3\), treating the contact at \(m=32\) by exact squaring.

For a unit row \(a\), apply the inequality to
\(S=\{x:\langle a,x\rangle>t\}\). Since \(t>0\), this set is
antipodal-free. We get
\[\sum_x(\langle a,x\rangle-t)_+=\langle a,v(S)\rangle-tm\le B.\] By
symmetry,
\(\mathbb E(|\langle a,X\rangle|-t)_+\le 2B/256=(2-\sqrt3)/4\). The
pointwise inequality \(\max_i z_i\le t+\sum_i(z_i-t)_+\) with
\(z_i=|\langle a_i,X\rangle|\) now gives the required upper bound. The
rows may be arbitrarily dependent.

\subsection{Why the first enumeration is
exhaustive}\label{why-the-first-enumeration-is-exhaustive}

Represent a cube vertex by the bit mask of its negative signs. Maximize
\(\langle u,v(S)\rangle\) jointly over unit \(u\) and sets of size
\(m\). This computes \(\sqrt{F(m)}\) by Euclidean duality. By signed
coordinate permutations we may suppose \(0\le u_0\le\cdots\le u_7\). For
such a direction select the \(m\) highest scoring vertices, breaking
ties by smaller integer mask.

Deleting a negative sign in bit zero or moving a negative sign from bit
\(j\) to a vacant bit \(j-1\) weakly increases its score and strictly
decreases its integer mask. Therefore a maximizing set exists which is
closed under these moves. Enumerate just these sets. Starting with the
empty set, append successively larger masks whose immediate predecessors
have all been selected. Every generated set is closed, and every closed
set occurs by appending its masks in increasing order. The recursion
updates all eight coordinates of the sum at each step and stops at size
47. Extra closed sets that do not arise from a direction are still
eligible cube subsets, so they preserve the exact maximum.
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/verification/ideals.py}{Order-ideal
enumerator}

\subsection{Independent verification by splitting coordinate
slices}\label{independent-verification-by-splitting-coordinate-slices}

For any subset of the \(j\)-cube, take the absolute values of its \(j\)
sum coordinates and sort them in decreasing order to form a
\emph{profile}. A profile \(p\) dominates \(q\) if every prefix sum of
\(p\) is at least the corresponding sum of \(q\). Domination implies
\(\|p\|_2\ge\|q\|_2\): summation by parts against the nonincreasing
nonnegative weights \(q_i\) gives
\(\langle p,q\rangle\ge\langle q,q\rangle\), and Cauchy--Schwarz
finishes the argument.

Split a subset into its last-coordinate slices of sizes \(a,b\) with
\(a+b=m\). Independently signed permutations of the first \(j-1\) axes
in each slice let two feasible profiles \(u,v\) be aligned, realizing
the sorted profile of \((u+v,|a-b|)\). This aligned candidate dominates
every unaligned sum: the sum of the \(h\) largest absolute coordinates
of a sum is at most the sum of the corresponding two top-\(h\) sums by
the triangle inequality. Replacing either input by a dominating profile
therefore remains a valid upper envelope. Inserting the common extra
coordinate \(c=|a-b|\) preserves the order because a new top-\(h\) sum
is the maximum of the old top-\(h\) sum and \(c\) plus the old
top-\((h-1)\) sum, with unavailable choices omitted.

At level zero both possible subset sizes have the empty profile.
Induction now gives a finite list of attainable profiles dominating
every feasible profile at each size. After each split discard dominated
profiles. At the final level the largest squared norm among the aligned
candidates is the exact maximum because every retained candidate is
attainable. Sizes larger than 47 cannot contribute to a slice of total
size at most 47. This algorithm uses neither an ordering of cube masks
nor a closed-set assumption. As a control it also reproduces the
centroid maxima over every one of the 65,536 subsets of the four-cube by
direct enumeration.
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/verification/slices.py}{Coordinate-slice
verifier}

\subsection{Attainment}\label{attainment}

Start with the four triples \((1,s_2,s_3)\) for \(s_2,s_3\in\{-1,1\}\).
Choose \(k-4\) triples. Replace each chosen triple \(p\) by \((p,1)\)
and \((p,-1)\). Pad to dimension \(d\) and normalize each row by the
square root of its number of nonzero coordinates. Up to overall sign,
each input agrees with exactly one of the original four triples. On its
block the maximum is 2 if the triple was split, and \(\sqrt3\)
otherwise. Indeed only the matching triple can have three agreements up
to sign. Every other triple has absolute dot product one in the first
three coordinates and adding the fourth coordinate gives absolute dot
product at most two before normalization.

Each block has probability \(1/4\). Averaging gives the displayed
formula exactly. The first program checks all 25 pairs \((k,d)\) and
every input using twelve times the squared projection, which is integral
for these rows. No assumptions about genericity, optimization
convergence or ties enter the upper bound.

\subsection{Verification and
provenance}\label{verification-and-provenance}

The Lean theorem
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/lean/BadScience.lean}{\texttt{BadScience.exact\_optimum}}
states both global optimality and attainment. The kernel checks a finite
inclusion/exclusion certificate for strict superlevel sets of sorted
directions and connects it to the real-valued theorem; the separate
Python calculations do not enter the Lean proof. The
\href{https://github.com/Aafimalek/novel-discoveries/actions/runs/47325471342}{successful
GitHub Actions run} used Lean 4.36.0 and reported only the standard
axioms \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound} for the terminal theorem. An independent
cone-subdivision checker, also included in the archive, verifies the
one-row bound with integer tests in \(\mathbb Z[\sqrt3]\) at every
terminal cone.

\textbf{Provenance.} Codex (OpenAI) derived the argument, wrote both
arithmetic verifiers and ran them for Aafi Khan Malek, who directed the
project. ChatGPT prepared this reading edition, checked the release
files and replayed the three Python verifiers. The finite table is
reproducible computation. Codex also formalized the full matrix theorem
in Lean and checked the upper bound using a separate geometric
computation.
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/lean/BadScience.lean}{Lean
theorem} ·
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/lean/README.md}{Replay
instructions}

\subsection{References and earlier
results}\label{references-and-earlier-results}

\begin{itemize}
\tightlist
\item
  Stefan Steinerberger,
  \href{https://arxiv.org/abs/2402.03205}{\emph{Bad Science Matrices}},
  arXiv:2402.03205. Candidate values in Sections 2.6--2.8.
\item
  A. Albors et al.,
  \href{https://doi.org/10.2140/involve.2026.19.443}{\emph{On the
  Structure of Bad Science Matrices}}, \emph{Involve} 19 (2026).
  Cell-sum methods, rectangular matrices, and optima through order four.
\item
  Shridhar Sinha, \href{https://arxiv.org/abs/2509.10580}{\emph{The
  Structure of Extremal Bad Science Matrices}}, arXiv:2509.10580.
  Extremal partitions and asymptotics.
\item
  The trureturing project,
  \href{https://the-omega-institute.github.io/trureturing-mdbook/Problems/albors-et-al-2024-bad-science-matrix-five.html}{\emph{Five-dimensional
  bad-science matrix optimality}}. The previously checked square
  order-five bound.
\end{itemize}

The
\href{https://github.com/Aafimalek/novel-discoveries/blob/a79c4d71a6b76f127362a6e771b3c3dc56e2e5b6/bad-science-matrices/paper/prior-work.md}{dated
literature comparison} documents the scope of the search. The claimed
advance over Steinerberger's square examples is the matching upper
bound, not the candidate numerical values.

\end{document}